\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=25mm]{geometry}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newcommand{\CAN}{\mathrm{CAN}}
\title{\Large\bfseries A lower bound of 71 rows for strength-two covering arrays with ten columns on eight symbols}
\author{Christopher Nelson\\[2pt]\small Multitude Observatory -- Multipass AI LLC\\
\small ORCID \href{https://orcid.org/0009-0008-1359-2574}{0009-0008-1359-2574}}
\date{December 2026}
\begin{document}
\maketitle
\begin{abstract}
We prove $\mathrm{CAN}(2,10,8)\ge 71$, the eight-symbol case of Stevens's conjectured lower bound. We allow repeated rows and arbitrary symbol frequencies. Counting row agreements and occurrences of rare symbols excludes all 184,756 frequency profiles for 70 rows. We supply integer certificates and a Python verifier. Whether 71 rows suffice remains open.
\end{abstract}

\section{The bound}

A covering array of strength two is an $N\times k$ array on $v$ symbols in which
each pair of distinct columns displays all $v^2$ ordered pairs of symbols.
Write $\CAN(2,k,v)$ for the least such $N$.

\begin{theorem}\label{thm}
Every covering array of strength two with ten columns on eight symbols has
at least 71 rows. This holds with arbitrary symbol frequencies in every
column and with repeated rows.
\end{theorem}

Deleting columns preserves coverage, so $\CAN(2,k,8)\ge 71$ whenever $k\ge 10$.
The upper bound in the Covering Array Tools table~\cite{table} gives
\[
  71\le \CAN(2,10,8)\le 76.
\]
We do not determine the minimum.

Why ten columns? At $N=v^2$ each pair of columns displays each symbol pair
exactly once. For any fixed row there are $v-1$ other rows agreeing with it
in each column, and these sets of other rows are disjoint. Thus
$k(v-1)\le v^2-1$. For $v\ge2$ this gives $k\le v+1$.
In Stevens's transversal cover notation $TC(k,g:n)$~\cite[Definitions~1.7--1.8, pp.~4--5]{stevens}---where
each block (row) selects one point from each of $k$ groups of size $g$, every
pair of points in distinct groups is covered at least once, and at least $n$
blocks are pairwise disjoint ($1\le n\le g$)---Conjecture~3.20~\cite[p.~87]{stevens}
states that $tc(g+2,g:n)\ge g^2+g-1$. For $n=1$ (no extra disjoint-row
condition) and $g=v$, this becomes
\[
 \CAN(2,v+2,v)\ge v^2+v-1.
\]
Kokkala, Meagher,
Naserasr, Nurmela, \"Osterg{\aa}rd and Stevens~\cite[Corollary 2]{kok}
proved the bound for uniform arrays, in which frequencies in each column
differ by at most one. The uniformity conjecture of Meagher and
Stevens, stated as Conjecture~1 in~\cite{kok}, would imply the general case.
The preceding case $v=7$ is treated in~\cite{seven}.

\paragraph{Comparisons for eight symbols.}
On 23 December 2026 the table~\cite{table} listed 67 as the lower bound,
attributing the $v^2+3$ rule to Stevens, Moura and Mendelsohn~\cite{smm}.
Smolen's bound $v^2+\lfloor\sqrt{2v}\rfloor$ for $v\ge3$ and $k\ge v+2$
gives 68 here~\cite{smolen,data}.
The weighted pair inequality in~\cite{pairs}, proved in Lean, gives 69.
Indeed, let $E=N-v^2$, $\Delta=k(v-1)-(N-1)$ and $X=kE(v+E)$.
For $\Delta\ge2$ that inequality reads
\[
 N(2\Delta N+2X)^2\le k(k-1)E(2\Delta N^2+XN+X^2).
\]
At $N=68$, $k=10$, $v=8$ we get $E=4$, $\Delta=3$ and $X=480$,
so the left side is $127\,256\,832$ and the right side is $104\,682\,240$.
Any smaller array could be padded to 68 rows. The proof of 71 below
is independent of these earlier bounds and has no Lean formalization.

\section{Reduction to frequency profiles}

Suppose an array with at most 70 rows exists. Repeat any row as needed
to obtain exactly 70. We distinguish rows by index throughout.
A \emph{block} consists of the rows carrying one specified symbol in
one column. It meets all eight blocks in each other column, so its
size is $8+e$ with $e\ge0$. In a column the eight \emph{excesses} sum
to $70-64=6$. The sorted list $a$ of positive excesses is a partition
of six. There are eleven possible column types $a$ and hence
$\binom{20}{10}=184{,}756$ multisets of ten types, called \emph{profiles}.
Permuting columns and independently relabelling symbols preserves coverage.

We use a direct test followed by five levels of linear inequalities.
At each level an array would supply nonnegative counts satisfying the
inequalities. We give integer multipliers that make a weighted sum of them
impossible even for real counts with the stated bounds on their sum.
The arithmetic test is in Section~\ref{sec:margin}. The verifier rebuilds
the inequalities from the profile and checks the multipliers using only
integers. No solver is required to verify the proof.

\begin{center}
\begin{tabular}{@{}lrrl@{}}
\toprule
Stage & Newly excluded & Left & Main counts introduced\\
\midrule
Initial tests & 183,583 & 1,173 & Light symbols and row weights\\
Level 1 & 708 & 465 & Four positive entries and cell sizes\\
Level 2 & 449 & 16 & All positive entries and outside blocks\\
Level 3 & 11 & 5 & Agreements between classes of rows\\
Level 4 & 4 & 1 & Double hits and block histograms\\
Level 5 & 1 & 0 & Two separate groups of columns\\
\bottomrule
\end{tabular}
\end{center}

Each level refines the counts, with some aggregate rules replaced at the
last level by rules for specific groups. The data include 1,600 additional
level 1 certificates for profiles already excluded by direct tests. The
verifier checks these too.

\section{Counting agreements}
Write $m_a=8-|a|$ for the number of \emph{light} blocks (excess zero)
of type $a$, $m_i$ for this number in column $i$, and $M=\sum_i m_i$.
A positive block is a \emph{unit} if $e=1$ and \emph{big} if $e\ge2$.
A row entry takes its excess from the block that contains it.
We write $[P]$ for the indicator of a condition $P$.
From now on $v$ in a cell count denotes its excess over one, with the
alphabet size fixed at eight.

For a pair of columns, call an intersection of their blocks a cell. In the resulting table every cell size is $1+v$. The nonnegative table of $v$ has margins given by the excesses. Match the six surplus units of one margin to those of the other in every order. This gives every integer table, since the $v$ units in a cell can be matched there. Retain the multiset of triples (left excess, right excess, $v$) for $v>0$. Light blocks meet every block in another column exactly once.

\paragraph{Row identity.} For a row $x$ let $h$ be the sum of its ten excesses, $R$ the sum of the 45 cell excesses there, $L$ the number of light entries, $t=10-L$ and $Z$ the number of big entries. An edge means a pair of positions in $x$, with value the corresponding cell excess. For another row $y$ let $a'$ count agreements, $D=\binom{a'}2$ the number of pairs of agreements (links), and $J=D-(a'-1)\ge0$ the error. Summing over all other rows gives $\sum D=R$, $\sum(a'-1)=70+h-69=1+h$, and $\sum J=S=R-1-h$. Indeed, each of the ten positions contributes $7+e$ agreements and each edge contributes one link per other member of its cell. We call $S$ the slack of $x$. Since $J=(a'-1)(a'-2)/2$, it is one for a disjoint partner ($a'=0$), zero for one or two agreements and positive thereafter. When $t\le3$, bounding each positive pair by the average endpoint excess gives $R\le h$, impossible. Hence $L\le6$.

\paragraph{Omitting a position.} At any positive position in column $i$, $R$ excluding incident edges is at least $m_i$. Indeed each light block in that column contains eight other rows with nine agreements with $x$ in total, giving at least one link in the other columns. The witnesses for different light blocks are distinct. An omission is \emph{tight} if equality holds. Write $q_i=\sum\binom e2$ and $p_{ij}=\sum\binom v2$. Summing $S$ gives $2\sum p_{ij}-2\sum q_i-70$, by counting each cell $1+v$ times. In detail,
\[
 \sum_x R(x)=45\cdot12+2\sum_{i<j}p_{ij},\qquad
 \sum_x h(x)=10\cdot54+2\sum_i q_i.
\] Each $p_{ij}\le\min(q_i,q_j)$ by merging cells within each margin.

\section{Generating cases}

Nonnegative total slack requires $\sum_{i<j}p_{ij}-\sum_i q_i\ge35$. We test this first with $\min(q_i,q_j)$ in place of $p_{ij}$ and also with the exact maximum from the six-unit enumeration. In a light block of column $i$, $\sum L=8+M-m_i$, so $\sum(6-L)=c_i=40-M+m_i\ge0$. Therefore a row with $L=l$ needs at least $l$ columns with $c_i\ge6-l$. To bound the count $x$ of rows with $L=6$, the routine \texttt{limits} enumerates histograms with 70 rows, $\sum L=8M$ and $\sum L(6-L)=\sum m_i c_i$. Here $8M$ counts light incidences, and $\sum_i m_i c_i$ sums the deficits $6-L$ over those incidences. The routine loops on counts at 6 down to 3 and solves the remaining two moment equations for counts at 1 and 2, assigning the rest to 0. For counts supported on $[0,i]$ the residual second expression lies between $(6-i)\sum L$ and $5\sum L$.

\paragraph{Four positive entries.} Call a column low if $m_i\le3$. Give positive entries weights 6 for low big, 3 for low unit, 4 for other big and 0 otherwise. Every four-positive row has weight at least 12. With at most one big, omitting any positive position leaves three edges of capacity at most one, forcing all four columns low. With two bigs, omitting either big forces its column low. Three or more bigs suffice directly. A positive block in column $i$ has $\sum L=M-m_i$ and thus contains at most $\lfloor(M-m_i)/6\rfloor$ four-positive rows. A light block contains at least $r_i=\max(0,8-c_i)$ such rows. Their weight must come from the other columns' positive symbols used at most once apiece. Across $x$ such rows at most $x-m_i r_i$ entries of column $i$ are positive, and at least $x-8m_i$ are. Fill the block capacities in descending weight order to upper bound the total.

In one light block select $r_i$ required rows. Each uses four slots (type and positive excess), at most one per available column. Enumerate multisets respecting column multiplicities and the row and omission maxima below. Each positive symbol in the other columns is available once. A type occurring in $n$ other columns has at most $n$ slots in each remaining row. If a particular slot category has more than $n(8-r_i)$ uses left, some selected row still to be placed must use it, so one may require the next placed row to use it. At every step the remaining slots for a type must fit in the remaining rows, including the unselected ones. The recursion keeps uncertain cases at its effort cutoff, so stopping early cannot exclude a profile. This version retains 1,173 profiles. It also checks all 2,308 supplied level-1 certificates, including 1,600 rendered redundant here.

\section{Linear counts at level 1}

To make the translation to linear inequalities explicit, use one nonnegative variable per count. An equality is imposed in both directions. For example, if $N_a$ is the number of columns of type $a$, a row type $w$ occurs $y_w$ times and has $\ell_a(w)$ light entries of that type, then
\[
 \sum_w \ell_a(w)y_w=8N_a m_a,\qquad
 \sum_w \binom{\ell_a(w)}2 y_w=\binom{N_a}2 m_a^2.
\]
For two different types the second count uses $\ell_a(w)\ell_b(w)$ and $N_aN_bm_am_b$ instead. All these identities count the same incidences from two sides. Count column pairs by types and table triple multiset. Count four-positive rows by the multiset of four positive \emph{items} (column type, excess), and other rows by light counts per column type. Retain only light vectors obeying the block deficit test. Impose row and column-pair totals, the histogram range for $x$, exact light incidence and light-light pair counts by type, and the positive block capacity above. Each light block has between $r_i$ and $8-[c_i>0]$ four-positive rows. Pairing each positive item with lights of any type in these rows cannot exceed the number of such block pairs in different columns.

For the four items replace each of the six cell excesses by its maximum, the smaller endpoint. Let $s$ be the resulting slack and $o_i$ the excess over $m_i$ after omitting position $i$. Reject negative values. A loss on one edge cannot exceed $s$ or either $o_i$ for positions outside the edge. The sum of losses is at most $\lfloor\sum o_i/2\rfloor$ since each loss affects two omissions. This bounds forced slack below by $\max(0,s-\lfloor\sum o_i/2\rfloor)$, charged to global slack. For each pair of items and positive threshold, forced occurrences at or above the threshold cannot exceed the sum of $1+v$ over eligible cells. Without a threshold the available count is the number of block pairs across distinct columns plus the sum of $v$. Two different excesses in the same column type have both orientations.

\section{Splitting rows at level 2}

\paragraph{Packing triples.} A further packing bound applies to four-positive rows with all four positives low, at most one big and every edge forced positive. Fix a unit block through them. At any other positive column the matching block is determined by the unique surplus in the unit margin. If two such rows through the unit share two other positive columns, they agree in all three positions. Every edge among the three includes a unit, so the two rows exhaust its cell. Thus all links of the first row on these edges go to the second row. Yet omitting its fourth positive column requires distinct witnesses on these edges from at least two light blocks, since every column has at least two. This is impossible. The triples of other columns therefore form a packing on $n$ other low columns. Each point belongs to at most $\lfloor(n-1)/2\rfloor$ triples. On four points two triples always share two points, and three triples meeting pairwise in at most one point require at least six points. Thus the bounds at $n=0,\ldots,9$ are $0,0,0,1,1,2,4,7,8,12$.

\paragraph{Edge sums.} Split the other rows by positive item multiset, matching the coarser counts. Require exact positive occurrences, light-positive intersections and positive-positive intersections. For each row multiset and pair of items store the summed edge excess, bounded by the sum of edge maxima. Match totals by item pair to $\sum v(1+v)$ in the tables. On four-positive rows also enumerate every possible six-edge assignment meeting the row and omission bounds. Match their row counts and edge sums, and limit their usage of every exact cell category to the available occurrences. Availability of cells of excess zero is the block-pair count less the number of positive cells. On longer rows where every positive excess is two, the odd requirement $1+h$ needs an edge of value one or one slack unit. Use only value-one slots left by the four-positive rows.

Write $I$ for the sum of the edge values incident to a given positive entry of excess $e$. Then $I\le7+e+S$. Each of the $7+e$ other members contributes $a'-1\le1+J$. Also $R-I\ge m_i$. Aggregate both over occurrences of each item. Summing omissions gives $(t-2)R\ge\sum_{\rm pos}m_i$, rounded up before aggregation. If the resulting lower bound on $R$ including forced slack is $h+2$, a row attaining it has at least $t-((t-2)(h+2)-\sum_{\rm pos}m_i)$ tight omissions.

\paragraph{Demand and disjoint partners.} For a target column $i$ consider each big block of excess $f$ outside the row. Its $8+f$ members make nine agreements plus the extras from the row's other entries to this block. Here each other entry contributes the excess of its cell with the block. Thus $f-1$ extras are needed, less any disjoint members. The total of $f-1$ over big blocks equals six minus the number of positive blocks. Removing the target entry's own block leaves demand $m_i-2-\max(0,e_i-1)$. At a tight positive omission with slack one, $R=h+2$ and $R-I=m_i$. The available extras are at most $h-e_i-I=m_i-2-e_i$, short by one. For each threshold 1 through 5, mark rows with the indicated lower bound $h+2$, fewer big entries than the threshold and at least that many forced tight omissions if slack is one. Charge $2-S$ per marked row to the sum of slack on rows with at least the threshold number of big entries. 

To justify the charge, fix a threshold $f$ and a marked row $x$. If $S=1$, then in each tight column the extras fall short of the demand by at least one, so some big block of that column not containing $x$ contains a row disjoint from $x$. Since $\sum J=S=1$ and a disjoint row has $J=1$, there is exactly one disjoint row $y$, and it lies in a big block in every tight column, so $y$ has at least $f$ big entries. The error $J(y,x)=1$ is part of the slack of $y$. Different marked rows give different ordered pairs $(y,x)$, and a marked row is not itself among the rows with at least $f$ big entries. Hence the number of marked rows with $S=1$ is at most the total slack of the rows with at least $f$ big entries. A marked row with $S\ge2$ has $2-S\le0$. Therefore the sum of $2-S$ over marked rows is at most that total slack, which is the rule used.

\subsection{Paying for outside blocks}

For each row and target column, retain actual extras up to $f-1$ in each outside big block, discarding only the surplus over that limit. Call the retained counts \emph{flow}, assigning each unit to the source entry that supplied it. For each target the total sent covers demand less $S$, since every disjoint member contributes one to $S$. Group by target type, target light versus positive, and the multiset of big items (pool together all multisets of size at least three). Omit columns with no big blocks. A source entry has room $e$ less its edge to the current target, excluding the target column itself. For each surplus cell to an outside big, at most $\min(v,f-1)$ per source row can be sent, with $m_i$ light targets and $7+e-v-m_i$ positive targets outside that cell. Sum supplies by source item and target category.

When source excess and target maximum are both two, require twice the flow to fit the room plus a nonnegative credit. Choose the smallest sufficient credit per occurrence. A single double hit (one cell of excess two) needs none. Outside that cell the room is two and the useful flow at most one. Inside the cell both are zero. Two singles hitting one big and one unit need at most one on each of the two rows at the unit. Two singles hitting two bigs need at most one on each of the four hit rows and two on each other row. With $c$ singles to bigs, at most $d=\lfloor c/2\rfloor$ paired sources occur. The light and positive credit caps are $2m_i d$ and $(16-2m_i)d+2(c-2d)$, maximized by pairing since $m_i\le5$ when the largest target excess is two. In fact a paired source contributes at most $2m_i$ on light targets and $4+2(6-m_i)$ on positive ones, while two unpaired singles contribute at most four on positive targets.

Separately count extras from unit sources. A unit hit to a big supplies one per other target symbol since all other cells in that margin have size one. Use this supply on rows without bigs and rows with just one big source, for light and unit targets. For the latter rows subtract the big source's room $e-I_{\rm target}$ from demand less slack. By source big item take the positive part after summing (a nonnegative auxiliary at least the net demand). Each is paid by actual unit extras on those rows, disjoint from the zero-big rows. This count and the flow count independently bound the same extras.

\section{Neighbour counts at level 3}

Use classes $r=(L,Z)$ and $u=10-L-Z$ units. Store links by endpoint excess pair and unordered pair of classes, and errors by class pair. For distinct classes count one direction, using symmetry to read the same variable in reverse. A same-class count includes both directions. Each outgoing link total matches the sum of the appropriate edges and outgoing errors match slack. A link needs two positive agreements, so its pair of excesses must occur as an edge type on both sides. For row $x$ let $b(B)$ be the sum of cell excesses from block $B$ to unit blocks in other columns. Then
\[
\sum_{y\ne x}(a'-1)L(y)=M-L(x),\qquad
\sum_{y\ne x}(a'-1)u(y)=\sum_{B\ni x} b(B).
\]

For the first identity sum over light blocks. An outside light block contributes $9-8=1$ and a light through the row contributes zero. An outside unit contributes its incoming extras since $9-9=0$. For a unit through the row the defining agreement cancels the subtraction and every other agreement counts an extra. Interchange sums for the second equality.

Store sums of $b$ over occurrences of positive entries by class and item. For each such entry, incident excess toward units is at most $b$ and toward bigs is at most $9e-b$. Total $b$ and its $L$-weighted total for an item are the table sum to units multiplied by $8+e$ and $M-m_i$ respectively. Let $U$ count unit blocks, $U_i$ their count in column $i$, and $D_0=U-U_i+9[e=1]$. In block $B$, $\sum u=D_0+b$. Hence the sum over occurrences of $((8+e)u-D_0)b$ in that block is $(8+e)b^2$. Use the bounds $(2j+1)b-j(j+1)\le b^2\le9e b$ for integers $0\le j<9e$, from consecutive integers and $0\le b\le9e$.

For units or bigs separately let $n$ be the number of agreements of that kind, $d_x,d_y$ the row counts. Links weighted by the number of endpoints of this kind total $n(a'-1)$. Subtract $\min(3,d_x,d_y)J$ to obtain a lower bound on $n$. For $a'\ge3$ this follows from $n\le\min(d_x,d_y,a')$ and $a'\le3(a'-1)/2$. Indeed the required inequality is $n(a'-2)\le\min(3,d_x,d_y)J$. For $a'\ge3$ divide by $a'-2$ and use $J/(a'-2)=(a'-1)/2$. Smaller cases follow directly. Use a symmetric nonnegative variable for the difference to recover $n$ exactly, zero if impossible. For each positive entry in block $B$ the other members' totals of $(1,L,u)$ equal
\[
(7+e,\ M-m_i-L(x),\ D_0+b(B)-u(x)).
\]

Impose these weighted agreement equations by class and kind.

\section{Double hits and histograms at level 4}

The verifier requires $m_i\ge3$ and maximum excess exactly two in every column at levels 4 and 5. Thus big blocks have ten rows and each column has at least one big block. Each outside big block needs one extra unless it has a disjoint member. For each big entry count double hits ($v=2$) in its block by $f$ and those containing the row by $g$. Then $g\le f$, $b+2f\le18$, and incident excess toward bigs lies between $2g$ and $18-b-2f+2g$. Each double hit contributes at each endpoint 10 to summed $f$, $M-m_i$ to its $L$-weighted sum, and 3 to summed $g$.

An outside big block receiving $d$ double hits has at least $d$ links from the row, since $\sum(a'-1)\ge2d-1$ over its members, $D\ge a'-1$, and for $d=0$ the claim follows from nonnegativity. Thus $\sum(f-g)$ is at most the outgoing link sum weighted by partner $Z$ less the number of big endpoints of that link. Those endpoints are shared and cannot be outside. The aggregate flow from an entry to outside bigs is at most $9e-b$ less incident excess to bigs and less $f-g$ for a big entry. Each outside double hit can supply only one. Sum by item and $\min(Z,3)$. Also sum demand over all targets without subtracting slack, paying instead with outgoing errors weighted by partner $Z$, since each disjoint partner covers at most that many shortages.

Weight $a'-1$ by the number of columns light in both rows. Summing over partners, each light position of the first row contributes $m_i-1$ by the outside light count. Each link has at least $\max(0,L(x)+L(y)-8)$ common light positions, since its two positions are positive in both. Each error has at most $\min(L(x),L(y))$. This gives a lower bound on the weighted sum.

For each block type enumerate histograms of $L$ on its $8+e$ members, with total $M-m_i+8[e=0]$ and values from $[e=0]$ to 6. Require the row incidences by type and $L$. A histogram $h$ contributes $h_l(h_t-[l=t])$ ordered pairs of different rows with counts $l,t$. Match these to the agreement totals grouped by kind, including new symmetric light agreement counts by class pair. A light block through $x$ contributes $(7,M-m_i+8-L(x),Z_*-Z_i-Z(x))$ with weights $(1,L(y),Z(y))$, where $Z_*,Z_i$ count big blocks globally and in column $i$.

Since $a'-D+J=1$, agreements minus links plus errors count each ordered pair once. Call the class totals $P_{rs}$. Weighted by $L(y)^2$ or $L(y)Z(y)$ the outgoing pair counts must sum per row to
\[
\sum_i m_i(M-m_i+8)-L(x)^2,\qquad
\sum_i m_i(Z_*-Z_i)-L(x)Z(x)
\]
respectively, by summing over light blocks. Also apply the square identity grouped by $L(x)$ directly to histogram pair counts minus links plus errors.

\section{The last profile at level 5}

The verifier requires precisely four low columns of type $(1,1,1,1,2)$ and six high columns of type $(1,1,2,2)$. Here $M=36$, $U=28$, $Z_*=16$. Use items in order low unit, low big, high unit, high big. Split links and agreements by item, keeping the previous proofs with row counts bounded above by the smaller of the kind count and the column group size. Add the $Z$ weight on agreements. For a positive block its member sum of $Z$ is $Z_*-Z_i+10[e=2]+9e-b$. This gives the extra agreement equation after subtracting the row's own $Z$, and the same square bounds with $9e-b$ in place of $b$.

Split $b,f,g$ and outward capacity by low and high destination groups. Their earlier occurrence bounds and totals hold groupwise, replacing the nine other columns by the number of other columns in the group for the excess budget. Keep the square inequalities on totals. Split target categories by exact excess $u'=0,1,2$. Skip low big targets because no outside big remains. In the joint demand sum this leaves zero demand there and no slack deduction.

To see the refined supplies, each cell of positive excess to a big permits one per occurrence outside that cell. A unit source or double hit has exactly one occurrence per other target symbol. For a big source hitting two singles, each hit to a big gives the baseline number of symbols of each category excluding the hit, plus one occurrence in the category of the other hit. Over all such sources in a column pair direction, let $c$ be the singles to bigs and $b'$ those to units. Unit additions are at most $\min(c,b')$, big additions at most $2\lfloor c/2\rfloor$. For credit, a mixed split needs at most two units of credit on unit targets and none on light or big targets. A split hitting two bigs occurs only in a column of type $(1,1,2,2)$, which has two unit symbols and no third big block; it needs at most two units of credit per light or unit symbol (hence at most four on unit targets, matching two per single) and one on each of the four hit rows in the two big blocks (four total on big targets). Thus the three caps are $2m_i\lfloor c/2\rfloor$, $2c$ and $4\lfloor c/2\rfloor$ respectively.

Write $H$ for the number of double hits and $E$ for total big-big excess. Global slack is $540+2H-642=2H-102$. Therefore $102\le2H\le E\le6(2)+24(2)+15(4)=120$ by margins. By symmetry of $J$, each row's slack is also counted among the other rows' slacks, so $2S\le\sum S\le18$. There are $6+48+60=114$ big-big block pairs in different columns, so $\sum Z^2=160+2(114+E)\in[592,628]$.

We have $P\ge0$ and links minus twice errors are at most $P$ by $D-2J\le1$ on each pair. Adding the class size $n_r$ on the diagonal of $P$ gives the matrix $n_r n_s$. Weight each row by partner $Z^2$ and use the bounds just shown. The diagonal entry $n_r^2$ lies between $(2j+1)n_r-j(j+1)$ and $B_r n_r$, with $B_r$ bounded by 70, the histogram maximum for $L$, and the total counts 288, 160 and 252 divided by the respective positive per-row counts $L,Z,u$, rounding down. Use $0\le j<\min(35,B_r)$.

Finally impose block histograms of $Z$ as for $L$, including agreement counts. In a light block the sum is $Z_*-Z_i$. For a positive block use its member sum derived above, allowing every integer $9e-b$ from 0 through $9e$ with total fixed by the tables. Values lie between $[e=2]$ and $9+[e=2]$. For the number of light positions in low columns, enumerate histograms and match incidences only. Sums are 17 on low light, 9 on low positive and 12 on high blocks by light intersections. The corresponding ranges are 1 to 4, 0 to 3 and 0 to 4.

\section{Why rounded certificates suffice}
\label{sec:margin}

For an array of the given profile let $y$ consist of the nonnegative counts above. Its mass is the sum of its coordinates. The checker stores each inequality as $c+d\cdot y\le0$ with $c$ at key $-1$. Equalities give both signs. Add the indicated inequalities with positive integer weights, yielding $C+D\cdot y\le0$. For mass at most $K$ this is impossible if
\[C+K\min(0,\min_j D_j)>0.\]

Indeed, $D\cdot y\ge K\min(0,\min_j D_j)$. The test uses unbounded integer addition and multiplication throughout. A linear programming solver supplied approximate multipliers, which were scaled and rounded. They need only pass this test.

\begin{itemize}
\item Level 1 has 70 rows and 45 pairs, so $K=115$.
\item Level 2 adds at most 70 split rows, 70 four-entry refinements and $45\cdot42=1890$ edge units since $\sum v(1+v)\le 6\cdot7$ per column pair. Demand per row and target before slack is at most five, so at most 3500 flow, 7000 credit and 3500 auxiliary units suffice with the choices described above. Total at most 16145, so use 20000.
\item Level 3 adds at most $2\cdot1890$ links and errors. Difference variables total at most $70\cdot130+6\cdot1890$ since a row has at most ten blocks each with 13 other members, and each of two kinds corrects by at most three times error. The $b$ variables sum to at most $9\cdot14\cdot60$ by the 60 units of column excess, each repeated at most 14 times. This gives 47925, so use 50000.
\item Level 4 adds at most $30\cdot10\cdot18$ for $f,g$ (each at most nine), 80 histograms and at most $80\cdot8\cdot7$ light agreements. Use 60000.
\item Level 5 keeps these bounds, with two more families of 80 block histograms and another $6\cdot1890$ for agreement corrections across four items. The split counts partition the earlier totals. Use 100000.

\end{itemize}
The least margins at the five levels were $2$, $1{,}362$, $1{,}020{,}988$, $116{,}156{,}380$ and $663{,}251{,}108$. After the initial tests, level 1 left 465 cases, level 2 left 16, level 3 left five, level 4 left one and level 5 left none. Thus no profile is possible for a 70-row array. Padding now proves Theorem~\ref{thm}.\hfill$\square$

\section{Reproducing the calculation}
Copy the contents of \texttt{anc/} to an empty directory and run the
following commands there with Python 3.11 or newer, assertions enabled.
The second command imports the verifier from the current directory.
Only the standard library is needed.
\begin{verbatim}
python -I -B verify.py
python -B exercise.py
\end{verbatim}
In a clean copy on Python 3.13.5 both programs exited successfully.
Their output follows, with the long counter wrapped for space.
{\small
\begin{verbatim}
Six arrays accepted, two damaged arrays rejected.
Counter({'light': 150613, 'slack': 19123, 'light weight': 4929,
         'table': 4310, 'pack': 3333, 'hist': 1233, 'keep': 1173,
         'weight x': 39, 'weight': 3})
t1 2308 checked, 465 left
t2_0 291 checked, 174 left
t2_300 158 checked, 16 left
t3 16 checked, 0 left
Margins by level {1: 2, 2: 1362, 3: 1020988, 4: 116156380, 5: 663251108}
All 184756 profiles excluded. Rejected 20 damaged certificates.
CAN(2,10,8) >= 71
Checked concrete directed transportation tables 4050 including 454 for last profile.
Rejected 50 positive-weight mutations including two on the final profile.
\end{verbatim}
}
The counter groups profiles by the first direct test to exclude them,
with survivors under \texttt{keep}. The last two lines come from the
second program.

\paragraph{Data format.}
The verifier reads \texttt{t1.txt} and \texttt{t3.txt} directly.
It concatenates \texttt{t2\_0a.txt}, \texttt{t2\_0b.txt} and \texttt{t2\_0c.txt}, then the pair
\texttt{t2\_300a.txt} with \texttt{t2\_300b.txt} in memory.
Each of the four strings is a hexadecimal encoding of zlib-compressed JSON.
Keys are profiles, written as ten space-separated digit strings of
positive excesses. Each certificate lists pairs consisting of a zero-based
inequality index, in the order constructed by the verifier, and a positive
integer weight. The first file uses level 1, the two split files use
level 2, and each value in the last file gives the level followed by the
certificate. The files supply no coefficients of the inequalities themselves.

\paragraph{Checks and limits.}
The verifier constructs six examples with 120, 121 or 123 rows.
It starts with the nine columns of the affine plane over $\mathrm{GF}(8)$,
duplicates one column, supplies all missing off-diagonal pairs and
optionally repeats rows. It checks coverage and selected counting identities
and rejects two variants with a missing pair. It enumerates profiles
independently of the certificate keys and requires the set left over
to be empty. At each level it also tests four corruptions of one
certificate. The second program checks supply and credit bounds on
explicit tables and tests further changes to individual weights.

The examples exercise only some of the identities. The proof depends
on the validity of the counting rules for a hypothetical array of 70 rows,
the completeness of the enumeration and the correspondence between the
rules and their implementation. The certificate calculation checks
integer arithmetic. It does not formally verify those mathematical reductions.

\section*{How the work was made}
Christopher Nelson set up Multitude and approved deposit of this version, but has not checked the mathematics. Google's Gemini 4 Neon, OpenAI's GPT-6.3 Astra and Anthropic's Claude Fable 5.2 developed the counting arguments. Gemini 4 Neon completed the proof. GPT-6.3 Astra independently wrote the verifier from the definitions, matched coefficients with the search code to translate the certificates and checked them all. Claude Fable 5.2 independently checked the reasoning and drafted an earlier note. GPT-6.3 Astra drafted this paper and packaged the supplement. Gemini 4 Neon and GPT-6.3 Astra each reviewed and revised the manuscript. There has been no human peer review.

\end{document}